\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[letterpaper,left=1.07in,right=1.07in,top=.94in,bottom=.94in,headheight=14pt,headsep=12pt,footskip=24pt]{geometry}
\usepackage{graphicx,xcolor,fancyhdr,titlesec,caption}
\definecolor{pine}{HTML}{235854}
\definecolor{folio}{HTML}{526463}
\fancypagestyle{body}{\fancyhf{}\fancyhead[L]{\sffamily\footnotesize\color{folio}Nodal domains of weakly coupled fermion species}\fancyfoot[R]{\sffamily\small\thepage}}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[R]{\sffamily\small\thepage}}
\titleformat{\section}{\large\bfseries\raggedright}{\textcolor{pine}{\thesection}}{.65em}{}
\titlespacing*{\section}{0pt}{2ex plus .6ex minus .25ex}{.8ex}
\usepackage[hidelinks]{hyperref}
\pdftrailerid{}
\hypersetup{pdftitle={Nodal domains of weakly coupled fermion species},pdfauthor={Mark Gladden - Astra models}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}\newcommand{\F}{\mathbb F}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\sgn}{\operatorname{sgn}}
\title{Nodal domains of weakly coupled fermion species}
\author{Mark Gladden - Astra models\\[3pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\thispagestyle{plain}
\makeatletter
\noindent{\color{pine}\rule{2.4em}{1.5pt}}\par\vspace{8pt}
{\noindent\raggedright\fontsize{24}{27}\selectfont\bfseries\@title\par}
\vspace{9pt}
{\noindent\begin{tabular}{@{}l@{}}\@author\end{tabular}\par}
\makeatother
\vspace{4pt}
\begin{abstract}
For a finite collection of distinguishable fermion species, we count the nodal domains of the lowest state antisymmetric within each species. All species have the same fixed population and copies of one real, smooth confining Hamiltonian. We assume its simple isolated sector ground state has two nodal domains and a regular node at distinct particle positions. Suppose pairs of species interact along the edges of a graph, with fixed nonzero edge ratios and no intercomponent terms. For smooth density interactions with rapidly decaying nonnegative Fourier density positive almost everywhere on a nonempty open set, or for Coulomb edges in three dimensions, the exact count at sufficiently weak coupling is \(2^{c}\), where \(c\) counts connected components. A Fourier square at a double node detects each active edge separately. In a separate three-dimensional anisotropic oscillator with two particles in each of two species, we compute the first-order change at a collision-free double node. It gives exactly two nodal domains on collision-free space for sufficiently weak inverse-square repulsion on all six pairs.
\end{abstract}

\section{Which product cells can communicate?}

For a product of real fermionic wave functions, the signs of the individual factors label regions of configuration space. A perturbation can join regions with opposite signs in two of the factors without changing the total sign. Consider three species with two regions each. If only the first two species interact, the sign of the independent third factor still separates regions. If the first interacts with the second and the second with the third, there is no such independent factor. The question is whether the exact eigenfunction actually permits both exchanges. A perturbation small in norm need not be small relative to a wave function where the latter vanishes.

We evaluate the first derivative of the eigenfunction at a point where precisely the two incident factors vanish. Each edge then tests itself, even when all couplings are switched on together. For a smooth edge under the Fourier-density hypothesis below, the identical sectors yield an integral of a square. Its strict positivity gives a path for a simultaneous odd exchange. The count follows by combining paths and exploiting exact factorization across uncoupled components. The graph algebra itself is elementary. A separate example treats the inverse-square potential, for which evaluating the perturbed state at a collision is unnecessary.

\paragraph{Related results.}
Ceperley's tiling theorem \cite{ceperley} relates nodal domains of a nondegenerate fermionic ground state by permutations. In a density-matrix setting Shumway and Ceperley \cite[Sec.~3.1, Eqs.~(9)--(10)]{shumway} describe the local unfolding of a product crossing and explicitly identify a node-avoiding paired exchange for four interacting fermions. Bressanini, Ceperley and Reynolds \cite[Sec.~3.2]{bcr} use the simultaneous exchange of the two spin pairs for four-electron singlet S atomic ground states; that argument exploits rotational symmetry. Mitas \cite{mitas} proves two-domain results for several spin-polarized models and analyzes arbitrarily weak correlations in unpolarized systems using a BCS variational wave function. Neither the paired exchange nor reconnection from four cells to two is the assertion at issue here. We identify a nonzero derivative for specified edges of a many-species Hamiltonian and evaluate a separate collision-free coefficient for an inverse-square Hamiltonian.

White and Stillinger \cite[Sec.~III, Eqs.~(13)--(21)]{white} determine the nodes of a three-electron harmonic doublet model, including planar and spherical sections for fixed particles. That is a shape result for a two-plus-one system. Wei \cite[Sec.~2, Cor.~3]{weipre} states a nodal maximality result for one species and discusses an uncoupled multispecies product. The talks \cite{wei} describe the single-species argument. We assume two domains for a single factor. The nodal-tube argument in \cite[Lemma~4]{weipre} uses nonvanishing spatial gradients on the truncated nodal boundary. At the product crossing here the \emph{full} gradient vanishes, although each factor has a regular zero. A continuation argument through regular nodes cannot decide which product cells join there.

\section{The finite graph and its ground state}
Let \(d\ge2\), \(n\ge2\), \(R=(r_1,\dots,r_n)\in(\R^d)^n\), and
\[
 H_*=-\tfrac12\Delta_R+U(R).
\]
Assume that \(U\) is smooth, real, permutation invariant, bounded below and confining (for example \(U(R)\to+\infty\) at infinity). We use the closed Schr\"odinger form, with compact resolvent. On the alternating subspace assume that the lowest eigenvalue \(E_*\) is simple and isolated. Choose a real normalized eigenfunction \(D\). The open set \(\{D\ne0\}\) has exactly two components, and there exists \(R_*\) with
\[
 D(R_*)=0,\qquad \nabla D(R_*)\ne0,\qquad r_{*i}\ne r_{*j}\quad(i\ne j).
\]
An odd permutation interchanges the positive and negative components. We always count domains in labelled spatial configurations with the real wave function in a specified symmetry sector, not on a quotient by permutations.

Let \(G=(\{1,\ldots,k\},E)\) be a finite simple graph, \(k\ge1\). For the \(a\)th species write \(R_a=(r_{ai})_{i=1}^n\). In the tensor product of the alternating subspaces set
\begin{align}
 H_\eta&=H_0+\eta V,\qquad H_0=\sum_a H_*^{(a)},\label{ham}\\
 V&=\sum_a T_a(R_a)+\sum_{ab\in E}\lambda_{ab}
                  \sum_{i,j=1}^n W_{ab}(r_{ai}-r_{bj}).\notag
\end{align}
All \(\lambda_{ab}\) are fixed nonzero real numbers. Each \(T_a\) is a smooth bounded real symmetric multiplication operator plus, only in dimension three, an optional finite permutation-invariant sum of intra-species Coulomb pair terms with fixed real coefficients. A smooth edge is real and has representation
\begin{equation}
 W_{ab}(x)=\int_{\R^d}e^{iq\cdot x}w_{ab}(q)\dd q,\qquad
 w_{ab}\ge0.\label{smooth}
\end{equation}
The even density is integrable and rapidly decaying, with all polynomial moments finite, and positive almost everywhere on some nonempty open set. Alternatively in dimension three an edge may have \(W_{ab}(x)=|x|^{-1}\). There are no terms joining different components of \(G\).

\begin{theorem}\label{graph}
For each such finite system there is \(\eta_0>0\) such that for \(0<\eta<\eta_0\) the lowest state of \eqref{ham} in the specified sector is simple. Its continuous real wave function has exactly \(2^{c(G)}\) nodal domains, where \(c(G)\) includes isolated vertices.
\end{theorem}

Figure~\ref{fig:orbit} shows the two three-species examples. Four species in two disjoint pairs therefore have four domains. A spanning tree of interactions leaves two. No bound on \(\eta_0\) uniform in the system size, edge ratios or trap is implied. A constant edge merely shifts the energy and must not count toward connectedness. Pointwise repulsion alone cannot replace \eqref{smooth}: it does not imply nonnegativity of the Fourier density. Conversely positive type does not require pointwise repulsion.

\begin{figure}[htb]
\centering
\includegraphics[width=\linewidth]{figures/edge-orbits.pdf}
\caption{Edge moves flip two species signs. Each row shows the orbit of the all-positive product cell, not all eight starting cells. In the first row species 3 cannot flip; in the second row the adjacent flips reach every even-parity sign vector. The last column gives the count under Theorem~\ref{graph}'s weak-coupling hypotheses.}\label{fig:orbit}
\end{figure}

\section{Testing a single edge at a double node}
At zero coupling the separately antisymmetric ground state and energy are
\(\Psi_0=\prod_a D(R_a)\) and \(E_0=kE_*\), with a positive sector gap.
The sector with a different number of particles or spin is not involved.
For the smooth terms use bounded perturbation theory. In three dimensions Hardy's inequality in relative coordinates gives
\(\|f/|x_i-x_j|\|_2\le C\|\nabla f\|_2\) for each pair. In particular, the Coulomb forms are infinitesimally form bounded by the starting kinetic energy. The form domains are common for small real or complex \(\eta\). Analytic perturbation of the isolated simple eigenvalue \cite[Ch.~VII]{kato} gives a real eigenbranch for real \(\eta\). It remains lowest and separated for sufficiently small \(|\eta|\): two-sided relative form estimates and the min--max principle preserve a gap between the lowest two ordered sector energies. Choose the normalization \(\langle\Psi_0,\Psi_\eta\rangle=1\). With \(Q=1-|\Psi_0\rangle\langle\Psi_0|\) on this sector,
\begin{equation}
 \Psi_1:=\left.\partial_\eta\Psi_\eta\right|_0
 =-\int_0^\infty e^{-t(H_0-E_0)}Q V\Psi_0\dd t .\label{res}
\end{equation}
Here \(V\Psi_0\in L^2\), by Hardy for Coulomb pairs. The gap gives convergence in \(L^2\).

Define the one-species density multiplier and feature
\[
 \rho_q(R)=\sum_i e^{iq\cdot r_i},\qquad
 F_q(t,R)=\big[e^{-t(H_*-E_*)}\rho_qD\big](R).
\]
For an edge \(ab\), choose the double node \(P\) with \(R_a=R_b=R_*\), and choose each other \(R_j\) in a nonnodal domain. Put \(S=\prod_{j\ne a,b}D(R_j)\), taking an empty product to be one. Coincidences between species at this test point are intentional, including for Coulomb. Write \(\mu_{ab}(\dd q)=w_{ab}(q)\dd q\) for a smooth edge.

\begin{lemma}\label{edge}
The eigenfunction has a uniform first-order expansion
\(\Psi_\eta=\Psi_0+\eta\Psi_1+O(\eta^2)\) on each compact set, with continuous coefficients. At \(P\),
\begin{equation}
 \Psi_1(P)=-\lambda_{ab}S C_{ab},\qquad
 C_{ab}=\int_0^\infty\int |F_q(t,R_*)|^2\,\mu_{ab}(\dd q)\dd t>0 .
 \label{coef}
\end{equation}
For a Coulomb edge \(\mu_{ab}(\dd q)=\dd q/(2\pi^2|q|^2)\) on \(\R^3\).
\end{lemma}

\begin{proof}[Smooth edges and strictness]
First suppose all potentials added to \(H_0\) are smooth and bounded. Interior elliptic estimates applied to the eigenvalue equation, then to its first-order remainder on nested compact neighborhoods, promote the \(L^2\) expansion to a local uniform one. More explicitly the remainder solves, after division by \(\eta^2\), an elliptic equation with bounded local smooth inhomogeneity (the coefficients consist of \(\Psi_0,\Psi_1\), powers of \(V\), and bounded energy difference quotients). Uniform \(L^2\) bounds then bootstrap to any fixed local Sobolev order.

At \(P\) the projection subtraction gives zero since \(\Psi_0(P)=0\). By the tensor product semigroup, every intra-species term and every other edge leaves at least one untouched \(D(R_*)\). The \(ab\) term factors under the Fourier integral into \(S F_q(t,R_*)F_{-q}(t,R_*)\). Reality makes this product \(S|F_q|^2\). To justify evaluation, shift the one-sector potential by a constant to be nonnegative. Gaussian heat kernel domination bounds the fixed-time map from \(L^2\) to \(L^\infty\); continuity follows from local regularity or \cite[Thm.~4.1]{bhl}. Applying the map to the eigenfunction shows that \(D\) is bounded. For \(0<t<1\), \(|F_q|\le C n\|D\|_\infty\) independently of \(q\). For \(t\ge1\) subtract the component along \(D\) in \(\rho_qD\), which contributes zero at \(R_*\); smooth for one fixed time and use the sector gap for the rest. The result decays exponentially, uniformly in \(q\), since \(\|\rho_qD\|_2\le n\). These estimates justify the integrals for the finite measure.

At a fixed \(q\), the short-time generator on \(\rho_q D\) gives
\begin{equation}
 F_q(t,R_*)=it\sum_i e^{iq\cdot r_{*i}}q\cdot\nabla_iD(R_*)+o(t).
 \label{small}
\end{equation}
To see this locally, use the full-space semigroup, which restricts to the sector on alternating data. Cut off \(\rho_qD\) smoothly outside a ball around the test point. The generator expansion of the compactly supported function follows by integrating the semigroup on its smooth image under \(H_*-E_*\). The omitted bounded tail at \(R_*\) is exponentially small in \(1/t\) by heat domination. The terms proportional to \(D(R_*)\) vanish. The displayed sum is real analytic in \(q\). If it vanished on an open set it would vanish identically, making the Fourier transform of \(\sum_i\nabla_iD(R_*)\cdot\nabla\delta_{r_{*i}}\) zero. Test functions supported near individual distinct positions would then force all the gradients to vanish. Thus on an open subset of the region of positive density the sum is nonzero. At each such \(q\) the time integral of the square is positive by \eqref{small}. This proves strictness.
\end{proof}

\begin{proof}[Coulomb terms]
A uniform expansion at the crossing must not be deduced from pointwise smoothness of a Coulomb eigenfunction at a coalescence. Let \(N=nk\), let \(B\) be Brownian motion in configuration space with generator \(\Delta/2\), and let \(A_\tau=\int_0^\tau |V(B_s)|\dd s\). A pair difference has covariance \(2tI_3\). The Gaussian Coulomb integral is maximal when its mean is zero and then equals \(1/\sqrt{\pi t}\). Consequently
\[
 \sup_X\mathbb E_X A_\tau\le M_0\tau+2M_1\sqrt{\tau/\pi},
\]
where \(M_0\) bounds all smooth terms and \(M_1\) sums the absolute pair strengths, with multiplicities. If the right side times \(r\) is \(\alpha<1\), ordering the \(m\) times in the \(m\)th moment and using the Markov property gives \(\sup_X\mathbb E_X(r A_\tau)^m/m!\le\alpha^m\). Subdivide any fixed time interval to obtain uniform finite exponential moments for every fixed \(r\).

Shift the total starting potential to be nonnegative. For real \(\eta\) the Feynman--Kac formula represents the perturbed heat operator. In its integrand expand the factor \(\exp(-\eta\int_0^\tau V(B_s)\dd s)\) to first order. Its remainder is bounded by \(\eta^2 A_\tau^2 e^{|\eta|A_\tau}/2\). Cauchy--Schwarz separates this factor from \(f(B_\tau)\), using
\(\sup_X\mathbb E_X|f(B_\tau)|^2\le(2\pi\tau)^{-3N/2}\|f\|_2^2\).
Indeed the first Cauchy--Schwarz factor is bounded by \((\sup_X\mathbb E_X A_\tau^4 e^{2|\eta| A_\tau})^{1/2}\), uniformly for small \(|\eta|\). Thus the expansion, for fixed \(\tau>0\), has remainder \(O(\eta^2)\) in the \(L^2\)-to-\(L^\infty\) operator norm. For real parameters its values have continuous representatives by Schr\"odinger semigroup continuity for local Kato positive parts and globally Kato negative parts \cite[Thm.~4.1]{bhl}. Here the bounded perturbations, locally smooth confining part, and the preceding pair estimate give exactly these conditions. For a fixed input the difference quotients are continuous representatives. Their convergence in sup norm gives a continuous first derivative, without a spatial derivative at any cusp. Applying
\(\Psi_\eta=e^{\tau E_\eta} e^{-\tau H_\eta}\Psi_\eta\) to the \(L^2\) eigenbranch proves the needed uniform expansion, including the crossing.

For identification of the coefficient, replace each Coulomb kernel by
\[
 W_\epsilon(x)=\frac{\operatorname{erf}(|x|/(2\sqrt\epsilon))}{|x|},
 \qquad \mu_\epsilon(\dd q)=\frac{e^{-\epsilon|q|^2}}{2\pi^2|q|^2}\dd q .
\]
The regularized operators have smooth bounded pair terms. Since \(0\le W_\epsilon\le |x|^{-1}\), Hardy and dominated convergence yield \(V_\epsilon\Psi_0\to V\Psi_0\) in \(L^2\). In \eqref{res} the integral for \(0<t<h<1\) is uniformly \(O(\sqrt h)\) in sup norm: heat domination bounds its unprojected integrand by \(C\|\Psi_0\|_\infty(1+t^{-1/2})\), and the projection term is uniformly bounded. On a compact time interval away from zero use fixed-time smoothing and the \(L^2\) convergence. The tail past a large time is uniformly small by smoothing and the sector gap applied after \(Q\). This identifies the \(C_b\) limit with the derivative already obtained. For a smooth tested edge the coefficient does not depend on Coulomb cutoffs elsewhere. For a Coulomb tested edge the integral of the square increases monotonically as the cutoff is removed. Its limit is finite by the uniform derivative convergence and strictly positive already at one cutoff by \eqref{small}. This proves Lemma~\ref{edge} for mixed graphs too. Only derivatives at zero coupling pass through the cutoff, not the intervals of validity of the regularized bridges.
\end{proof}

\section{From local exchanges to the exact count}
Let \(\mathcal P=(S_n)^k\) act on configurations, with character
\(\chi(p)=\prod_a\sgn(p_a)\). A nodal domain is a connected component of the open nonzero set and thus path connected. We use the following form of the tiling principle \cite{ceperley}.

\begin{lemma}\label{tiling}
The permutation images of one domain exhaust the nonzero set of a continuous simple lowest state in this character sector of a local Schr\"odinger form. The conclusion also holds on configuration space with the three-dimensional pair collision sets deleted for the inverse-square form below.
\end{lemma}
\begin{proof}
Let \(O\) be the union of the images and \(f=\mathbf1_O\Psi\). Then \(f\) transforms by \(\chi\). It lies in the form domain with \(\nabla f=\mathbf1_O\nabla\Psi\) almost everywhere. For clarity, on almost every coordinate line a Sobolev representative of \(\Psi\) is locally absolutely continuous and agrees with the continuous representative. Restricting to the intervals of \(O\) on that line introduces no jumps: every finite boundary value is zero. The variation of the restricted function on any segment is bounded by the integral of \(|\partial_i\Psi|\) there, by decomposing into those intervals. The line characterization of \(H^1\) proves the gradient assertion. For the deleted pair collisions almost every coordinate line misses them, since each collision subspace has codimension three and its projection onto the transverse coordinates is null. The same proof applies. Multiplication weights in the form stay integrable on restriction. Testing the eigenvalue equation by \(f\) gives \(h[f,f]=h[\Psi,f]=E\|f\|^2\). If the orbit missed a domain, \(f\) would be a nonzero lowest state not proportional to \(\Psi\), contradicting simplicity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{graph}]
First take a connected graph. Choose a fixed point \(X\) in an unperturbed product cell, say with all signs positive. Its perturbed domain is \(\Omega_\eta\) for \(\eta\) sufficiently small. Every element of \((A_n)^k\) sends \(X\) to its original product cell, so it is joined to \(X\) there by a compact path. The positive minimum of \(|\Psi_0|\) on each such path and Lemma~\ref{edge} give persistence for small \(\eta\). There are only finitely many paths to choose. This step also works for an isolated species, using the uniform expansion without an edge.

At the double node of edge \(ab\) fix the spectator coordinates and set \(u=D(R_a), v=D(R_b)\), holding their complementary local coordinates fixed. Regularity of the node permits a smooth local section in these two variables. Dividing by the fixed nonzero spectator product \(S\), the unperturbed function is \(uv\), and its first correction at the crossing is \(-\lambda_{ab}C_{ab}\). On a small fixed closed segment
\[
       v=-\sgn(\lambda_{ab})u,\qquad -h\le u\le h ,
\]
the first correction divided by \(S\) has sign \(-\sgn(\lambda_{ab})\) and magnitude bounded below. The zeroth order term has this sign or is zero. The uniform \(O(\eta^2)\) error is smaller than the first-order margin for all sufficiently small \(\eta>0\). This gives a path of one sign between two fixed nonnodal endpoints whose species sign vectors differ exactly in positions \(a,b\).

To apply the move at \(X\), choose a permutation mapping the first endpoint's original cell to the original cell of \(X\); independently chosen odd permutations can change any specified species signs. Its image of the segment is still nonnodal. The second endpoint now lies in the original cell of \(p_{ab}X\), where \(p_{ab}\) acts by a fixed transposition in each endpoint species. Join the first endpoint to \(X\) and the second to \(p_{ab}X\) by compact paths inside their respective original cells. These paths keep a fixed margin and persist as before. Thus \(p_{ab}\) stabilizes \(\Omega_\eta\). This relabelling matters: a single unpermuted segment does not simultaneously bridge both signs at the same crossing. Take the minimum over finitely many smallness intervals.

Modulo \((A_n)^k\), an edge transposition pair has vector \(e_a+e_b\in\F_2^k\). Along a tree path these vectors sum to the vector of its endpoints. With any fixed root they therefore span all even-weight vectors of a connected graph. The stabilizer contains \(\ker\chi\) and cannot contain anything else since a sign reversal cannot preserve a domain. The orbit has index two, and by Lemma~\ref{tiling} it exhausts the nonzero set. This includes a one-vertex graph, where the alternating group alone suffices.

For several components \eqref{ham} is exactly a tensor sum of component Hamiltonians in the product of their character sectors. The simple lowest state is their product. Its nonzero set is the Cartesian product of the component nonzero sets. Each product of domains is connected, and projections of a connected set stay in one domain of each factor. The number of domains is consequently \(2^{c(G)}\).
\end{proof}

\section{A collision-free inverse-square bridge}
The preceding Coulomb proof used smoothing at coincident positions. For the inverse-square singularity the kinetic form still controls the potential, but the Brownian estimate used there no longer applies at a collision. In an anisotropic oscillator one can choose two \emph{different} nodal configurations and compute the resulting off-diagonal coefficient.

\begin{theorem}\label{inv}
In \(\R^3\) take four particles in the same harmonic potential
\(\frac12\sum_{i=x,y,z}\omega_i^2 r_i^2\), with \(0<\omega_x<\min(\omega_y,\omega_z)\), and kinetic energy \(-\Delta/2\) per particle. Impose antisymmetry within each of two species of two particles. Use the form sum of the oscillator and \(g\sum_{p<j}|r_p-r_j|^{-2}\) on the oscillator form domain, including all six pairs. No additional potential or boundary condition at a collision is imposed. For sufficiently small \(g>0\) the unique lowest state up to normalization has exactly two nodal domains on
\[
 \mathcal X=(\R^3)^4\setminus\bigcup_{p<j}\{r_p=r_j\}.
\]
\end{theorem}

Let \(\phi_0(r)=\prod_i(\omega_i/\pi)^{1/4}\exp(-\tfrac12\sum_i\omega_i r_i^2)\).
The unique normalized two-particle sector ground state
\[
 D(r_1,r_2)=\sqrt{\omega_x}(r_{2x}-r_{1x})\phi_0(r_1)\phi_0(r_2)
\]
is the Slater determinant of the ground orbital and the first \(x\)-excited orbital. It has two half-space domains. Given \(a,\ell>0\) set
\[
 R=((0,-a,0),(0,a,0)),\qquad S=((0,-a,\ell),(0,a,\ell)).
\]
Both are regular nodes and \((R,S)\in\mathcal X\); see Figure~\ref{fig:bridge}. For \(t>0\) set
\[
 \sigma_i=\frac{1-e^{-2\omega_i t}}{2\omega_i},\quad
 b=ae^{-\omega_y t},\quad d=\ell e^{-\omega_z t},\quad
 C_0=\frac{\omega_x\omega_y\omega_z}{\pi^3}e^{-2\omega_y a^2}.
\]
In this section \(d\) denotes a displacement, not the space dimension.

\begin{figure}[htb]
\centering
\includegraphics[width=\linewidth]{figures/separated-crossing.pdf}
\caption{Two coordinate spaces at the inverse-square test point (schematic). A: the four particle positions are shown in the \(yz\)-plane at \(x=0\). B: in the local coordinates \(u=D(R'),\ v=D(S')\), the dashed axes are the unperturbed nodes. The solid segment is a path, not a node: by Lemma~\ref{explicit} the perturbed state is negative along a sufficiently short segment for small \(g>0\). No perturbed contour is plotted.}\label{fig:bridge}
\end{figure}

\begin{lemma}\label{explicit}
The actual first derivative at \(g=0\) at \((R,S)\) is
\begin{align}
 \Psi_1(R,S)&=-\frac{\omega_x C_0 e^{-\omega_z\ell^2}}4
 \int_0^\infty\sigma_x^2e^{2\omega_x t}\,J(t)\dd t<0,\label{formula}\\
 J(t)&=\int_0^\infty\frac{u^{-1/2}
 (1-e^{-b^2/A_y})e^{-d^2/(4A_z)}}{A_x^{3/2}\sqrt{A_y A_z}}\dd u,
 \qquad A_i=u+\sigma_i.\notag
\end{align}
\end{lemma}

\begin{proof}
We first compute with the Fourier density of \(|x|^{-2}\) multiplied by \(e^{-\epsilon|q|^2}\). With our convention the unregularized density is \((4\pi |q|)^{-1}\). Indeed insert \(|q|^{-1}=\pi^{-1/2}\int_0^\infty u^{-1/2}e^{-u|q|^2}\dd u\) and invert each Gaussian. Away from the origin this gives \(\tfrac14\int_0^\infty u^{-2}e^{-|x|^2/(4u)}\dd u=|x|^{-2}\), equivalently the same identity as tempered distributions. The regularized eigenfunction derivative at \((R,S)\) is the negative integral of \(F_q(t,R)\overline{F_q(t,S)}\) against time and this regularized measure. This is the same tensor factorization as before, with the two intra-species contributions zero.

For completeness, the ground-orbital transform of the harmonic semigroup sends the coordinate of each particle to an independent Gaussian with mean \(e^{-\omega_i t}r_i\) and variance \(\sigma_i\). This follows from the transformed generator \(\tfrac12\Delta-\sum_i\omega_i r_i\partial_i\), or directly from Mehler's kernel. Measuring the one-sector energy relative to its alternating ground state instead of the two-particle orbital ground adds the factor \(e^{\omega_x t}\). Thus \(F_q(t,R)\) equals \(\sqrt{\omega_x}e^{\omega_x t}\phi_0(r_1)\phi_0(r_2)\) times
\(\mathbb E[(Y_{2x}-Y_{1x})(e^{iq\cdot Y_1}+e^{iq\cdot Y_2})]\)
under those Gaussians. The two \(x\) means vanish. Taking the indicated Gaussian first moments gives
\begin{align}
 |F_q(t,R)|^2&=4\omega_x C_0\sigma_x^2 e^{2\omega_x t}q_x^2
          e^{-\sum_i\sigma_i q_i^2}\sin^2(bq_y),\label{mehler}\\
 F_q(t,S)&=e^{-\omega_z\ell^2}e^{iq_z d}F_q(t,R).\notag
\end{align}
Integrating first over \(q\), the \(q_x^2\) moment yields \(\sqrt\pi/(2A_x^{3/2})\), the sine square yields \(\sqrt\pi(1-e^{-b^2/A_y})/(2\sqrt{A_y})\), and the phase in the \(z\) coordinate yields \(\sqrt\pi\,e^{-d^2/(4A_z)}/\sqrt{A_z}\). With the cutoff each \(A_i\) is increased by \(\epsilon\). Without the cutoff this is exactly \eqref{formula}. In particular positivity follows from the specific direction of translation and the Gaussian integral, not from a general positivity principle for off-diagonal Gram entries.

For absolute convergence one can discard the phase before integrating and bound by the diagonal integrand. When \(t\le1\), all \(\sigma_i\asymp t\), and with \(u=tv\) the integrand after integration in \(u\) is bounded by a constant times
\(t^2 t^{-2}\int_0^\infty v^{-1/2}(1+v)^{-5/2}\dd v\).
For \(t\ge1\), \(\sigma_i\) are bounded above and below and \(1-e^{-b^2/A_y}\le b^2/A_y\). The time integrand is \(O(e^{-2(\omega_y-\omega_x)t})\). These bounds justify interchanging the diagonal nonnegative integrals, then using the resulting absolute majorant for the phased integrals and removing the cutoff. The integrand in \eqref{formula} is strictly positive for \(t,u>0\).

It remains to identify this integral as the derivative of the singular Hamiltonian, rather than the limit of a set of smooth examples. Write \(\mathcal Q\) for the oscillator form domain with the form norm after a positive shift. Pair Hardy bounds give \(\sum_{p<j}\|f/|r_p-r_j|\|_2^2\le C\|\nabla f\|_2^2\). Thus for small \(|g|\) the forms are closed on \(\mathcal Q\), with compact resolvent and a simple analytic lowest branch in the symmetry sector as before. To differentiate the weak equation, take \(L=H_0+B\ge1\) on the sector. On a small circle about \(E_0\) the form resolvent can be written
\[
 (H_g-z)^{-1}=L^{-1/2}
 [I-(B+z)L^{-1}+gL^{-1/2}VL^{-1/2}]^{-1}L^{-1/2}.
\]
The middle perturbation is bounded by Hardy's inequality. The middle inverse has a uniformly convergent Neumann expansion about \(g=0\) on this circle. The spectral projection therefore gives an analytic eigenvector in \(\mathcal Q\), using the same intermediate normalization. Differentiating yields
\[
 (H_0-E_0)\Psi_1=-Q V\Psi_0\quad\text{in }\mathcal Q^*,\qquad
 \langle\Psi_0,\Psi_1\rangle=0.
\]
Here \(Q\) acts on the dual by transposition. The source need not belong to \(L^2\). In the present model it does not: on an open patch of a cross-species coincidence plane both determinants are nonzero and the positive pair sum has squared singularity \(r^{-4}\) in three transverse dimensions. The reduced inverse is nevertheless bounded \(Q\mathcal Q^*\to Q\mathcal Q\), since the gap bounds \((B+E_m)/(E_m-E_0)\) for \(m>0\).

Write \(W_\epsilon\) for the Gaussian convolution of \(|x|^{-2}\) in three dimensions. It converges smoothly off zero to \(|x|^{-2}\), and \(W_\epsilon(x)\le C|x|^{-2}\) uniformly. Indeed scaling reduces the estimate to a fixed Gaussian. For \(|x|\le2\) its convolution is bounded by local integrability. For \(|x|>2\), splitting into \(|y|<|x|/2\) and its complement in \(\int |y|^{-2}G(x-y)\dd y\) bounds the first term by \(C|x|e^{-c|x|^2}\) and the second by \(4|x|^{-2}\). Local derivative convergence follows by cutting the kernel near zero and using Gaussian tail decay on the separated part. For a pair distance \(r\), the source error tested against \(f\) obeys
\[
 |\langle f,(W_\epsilon-r^{-2})\Psi_0\rangle|
  \le \|f/r\|_2\,\|r(W_\epsilon-r^{-2})\Psi_0\|_2.
\]
The second factor tends to zero by dominated convergence, since \(\Psi_0/r\in L^2\). Summing pairs gives convergence in \(\mathcal Q^*\) of the sources and of their projected versions, hence convergence in \(\mathcal Q\) of the regularized derivatives. This is strong convergence on the fixed input \(\Psi_0\), not a claim of norm convergence of the potential operators. On a compact subset of \(\mathcal X\) the forcing terms in their difference equation converge to zero in every local smooth norm, including the scalar energy derivatives by form convergence. Interior elliptic estimates on nested neighborhoods now give uniform convergence there to the actual derivative. This proves the identification at \((R,S)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{inv}]
On a compact neighborhood of the separated point all coefficients are smooth. In particular the analytic \(L^2\) ground branch has the uniform expansion with remainder \(O(g^2)\) there: write \(\Psi_g=\Psi_0+g\Psi_1+g^2w_g\). The \(w_g\) have bounded \(L^2\) norm and solve an equation with elliptic part \(H_g-E_g\) and locally smooth uniformly bounded right sides of all fixed derivative orders, since the right side is \([(E_g-E_0-gE'_0)/g^2]\Psi_0+[(E_g-E_0)/g-V]\Psi_1\). Iterating interior estimates and applying Sobolev embedding proves the assertion. The same argument works along any compact old path in \(\mathcal X\).

Use the local coordinates \(u=D(R'),v=D(S')\). By Lemma~\ref{explicit} the first derivative stays strictly negative on a short fixed segment \(v=-u\), wholly inside \(\mathcal X\). The product term is \(-u^2\), so this segment persists as a negative bridge for sufficiently small positive \(g\). Its endpoints are in the two product cells with opposite factor signs. In this oscillator each old product cell is convex. Removing the finitely many codimension-three affine collision spaces leaves it path connected: between two given collision-free points one may choose an intermediate point in the cell outside the affine spans of either endpoint with each collision space, all proper subspaces or their translates. Both straight segments then avoid collisions. Thus one can attach compact paths from the bridge endpoints to a base point and its simultaneous exchange as in the graph proof. All the paths have positive distance from the deleted set. The stabilizer contains the simultaneous transposition, and sign-changing permutations cannot stabilize the domain. Lemma~\ref{tiling} for the common form domain gives the two domains. The proof assigns no value to the inverse-square eigenfunction at a collision.
\end{proof}

For an indication of the scale of the separated coefficient, taking
\((\omega_x,\omega_y,\omega_z)=(1,1.7,2.3)\), \(a=0.6\) and \(\ell=0.35\) gives approximately \(-0.00880069\) in \eqref{formula}. The sign in the theorem follows from the integral, not from quadrature. Neither this model nor the graph argument controls how the nodes evolve at larger coupling.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\clearpage
\section*{Further context for the edge test}

\paragraph{Crossings and exchanges.}
Ceperley \cite[Sec.~3.3, Eq.~(36)]{ceperley} expands a thermal density matrix at a nodal critical point: the sign of the change in inverse temperature can select which branches of a saddle connect. His tiling and exchange-cluster arguments \cite[Secs.~2.1, 4 and App.~B]{ceperley} count cells once paths avoiding the node are available. Neither the thermal parameter nor the existence of such paths determines the ground-state response to a specified interaction. Caffarel, Krokidis and Mijoule \cite{ckm} exhibit a coupled-oscillator eigenfunction whose cell count changes as the potential varies. Beck, Gupta and Marzuola \cite{bgm} determine the opening of a Dirichlet eigenfunction crossing when a side of a rectangle is deformed. In fermionic examples, Bressanini \cite{br12} distinguishes avoided crossings from electron correlation, and Towler \cite[Sec.~V]{towler} illustrates pocket fusion in a trial state for beryllium. These are precedents for the geometry, not tests for which edges of a many-species Hamiltonian produce a passage.

\paragraph{Excitation amplitudes and the strict sign.}
Hapka, Przybytek and Pernal \cite[Eq.~(41)]{hpp} separate the first-order correction of a monomer product into terms that excite one monomer and terms that excite both; the latter have a denominator equal to the sum of the two excitation energies. Pedersen, S\'anchez de Mer\'as and Koch \cite[Eqs.~(6), (25)--(26)]{psk} exploit the negative sign of the doubles-amplitude matrix in their orbital CC2 model to factor it by Cholesky decomposition. Neither statement guarantees a strictly signed value of the exact wave function's derivative at a node. For the Fourier step of Lemma~\ref{edge}, Simon-Gabriel and Sch\"olkopf \cite[Thm.~18]{sgs} prove that a sufficiently smooth translation-invariant kernel with spectral support of positive Lebesgue measure distinguishes compactly supported distributions of the corresponding order. This covers the nonzero distribution of point derivatives in \eqref{small}; the identification of that distribution from the matched nodes is the step specific to the edge test.

\paragraph{Singular interactions.}
The exponential moment used in the Coulomb argument is the classical Khasminskii estimate for Kato potentials, stated by Boldt and G\"uneysu \cite[after Def.~2.4]{bg}. The many-particle Hardy inequality of Hoffmann-Ostenhof, Hoffmann-Ostenhof, Laptev and Tidblom \cite[Thm.~2.1]{hhlt} bounds the sum of inverse-square pair forms in dimension at least three. These are bounds on paths and forms, respectively, not evaluations of the eigenfunction derivative. Among exactly treated inverse-square systems, Johnson and Quiroga \cite{jq} reduce a two-dimensional parabolic model to an angular problem; Khare's higher-dimensional fermionic oscillator \cite{khare} includes an additional three-body interaction. Neither is the anisotropic three-dimensional pair-only problem of Theorem~\ref{inv}.

\end{document}